\documentclass[11pt,a4paper]{article}
\usepackage[margin=24mm,top=23mm,bottom=24mm]{geometry}
\usepackage{lmodern,amsmath,amssymb,microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Periodicity of multi-state Grover walks on finite abelian groups and absolute zeta functions on cycles},pdfauthor={Hidenobu Sugawara}}
\title{Periodicity of multi-state Grover walks on finite abelian groups and absolute zeta functions on cycles}
\author{Hidenobu Sugawara}
\date{3 January 2027}
\newcommand{\head}[1]{\par\addvspace{7pt}{\large\bfseries #1}\par\nobreak}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\lcm}{\operatorname{lcm}}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\absz}{\mathcal Z}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\makeatletter
\renewcommand{\maketitle}{{\centering\Large\bfseries \@title\par}\vspace{6pt}{\centering\@author\quad{\small\href{https://orcid.org/0009-0005-7851-3142}{ORCID 0009-0005-7851-3142}}\par{\small\href{mailto:sugawara@0mega.jp}{\texttt{sugawara@0mega.jp}}\quad\@date}\par}\vspace{5pt}\hrule\vspace{5pt}}
\makeatother
\begin{document}
\maketitle
\textbf{Abstract.} We characterize periodicity of moving-shift Grover walks on finite abelian groups by algebraic integrality of the traces of their Fourier blocks. The same criterion applies when a label permutation reverses displacements. For an odd number of labels, periodicity is equivalent to a uniform displacement distribution on a coset. We give finite tests for periodicity and a fourth-power criterion for the usual flip-flop walk on finite regular multigraphs of odd degree. On an $N$-cycle ($N\ge2$) with $L$ consecutive symmetric labels, $L$ odd and at least three, both walks are periodic exactly when $N$ divides $L$, with least periods $2N$ and $4$. Applying the absolute zeta formalism to the corrected moving-shift determinant yields a reflection formula for every periodic cycle in this family. For $N=L$ odd composite, we correct the block polynomial in Lemma 1 of Akahori, Konno, Sato and Tamura and all three identities of their Theorem 4. Their period conclusions stand.

{\small\textit{Keywords.} Grover walk, periodicity, finite abelian group, absolute zeta function.\par
\textit{2020 Mathematics Subject Classification.} 81P68, 05C50, 11M41.}

\head{1. Introduction}
When does a discrete quantum walk return every state exactly to its initial value at the same positive time? For a moving shift, repeated displacements can change this question even on a fixed group. We treat the displacement list as a probability distribution by sampling its labels uniformly.

\textbf{Prior results.} Kajiwara et al.\ \cite[arXiv version, Thm.~2.2]{three} classified the three-state moving shift on cycles. Akahori et al.\ studied absolute zeta functions in that case \cite{early} and treated general odd state counts in \cite{ak}. Their Theorems 2, 3, 5 and 6 (arXiv v1, Theorems 4.1, 4.2, 4.9 and 4.10) give the periods for prime $L$, for $N=L$, and nonperiodicity when $N$ has a divisor greater than one coprime to $L$. For consecutive labels with $L=N$, each displacement in $\Z/N\Z$ occurs once. This moving shift on the complete graph with a loop at each vertex is studied in \cite{ito,ts}.

\textbf{Main results.} Theorem~1 proves that integrality of all block traces suffices for periodicity. Theorem~2 converts this test into a classification by cosets for odd label counts. Theorem~3 compares the two shifts, allowing the reversing permutation to have order greater than two. For the usual involution, Proposition~3.2 presents the odd-degree integrality argument of \cite[Lemma~3.1, proof]{transfer} as a periodicity criterion for finite regular multigraphs with loops. It also rules out the cubic case in \cite[arXiv version, Question~4.11]{ksy}. See also \cite{cubic}.

Proposition~3.3 gives finite test times for the two shifts. For the character decomposition see \cite{god}. For the use of cyclotomic polynomials in periodicity tests see \cite{hk}. Here the trace condition alone suffices, even with repeated labels, because the determinant expansion uses the same condition at powers of each character.

On cycles, finiteness for $N\mid L$ already follows from the case of $L$ labels on the $L$-cycle by restricting frequencies. Theorem~4 gives the least periods and establishes the necessity of $N\mid L$ for arbitrary odd $L\ge3$, even when every prime divisor of $N$ divides $L$, as in $(L,N)=(9,27)$. Section~4 also explains why correcting block multiplicities can leave the period unchanged. Corollary~5 applies known absolute zeta identities to the corrected determinant. For $N=L$ odd composite, Theorem~6 shows that the ratio of the corrected absolute zeta function to the published one has a pole at $z=-L^2-p$ of order $\varphi(p)(L/p-2)$, where $p$ is the least prime divisor of $L$.

\newpage
\head{2. A trace criterion on finite abelian groups}
Let $G$ be a finite abelian group written additively. Choose $L\ge2$ labels with displacements $d_j\in G$, allowing repetitions. On $\C^G\otimes\C^L$ put
\[
 S e_{x,j}=e_{x+d_j,j},\quad s=L^{-1/2}\sum_j e_j,\quad A=2ss^*-I,\quad U_M=S(I\otimes A).
\]
For a walk $U_X$ of type $X$, let $T_X$ be the least positive integer with $U_X^{T_X}=I$, or infinity if none exists. For $\chi\in\widehat G$ put
\[
 \mu=L^{-1}\sum_j\delta_{d_j},\quad z_j=\chi(d_j),\quad
 a_\chi=\sum_x\mu(x)\chi(x),\quad K_\chi=\operatorname{diag}(z_j)_j .
\]
By the usual character decomposition (see \cite{god}), translation by $d_j$ acts by $z_j$ on the normalized conjugate character. Thus $U_M$ has blocks $B_\chi=K_\chi A$.

\textbf{Theorem 1.} The following are equivalent: $T_M<\infty$; every $\tr B_\chi$ is an algebraic integer; every $2a_\chi$ is an algebraic integer.

\textit{Proof.} Finite order implies that each trace is a sum of roots of unity. The last two conditions agree since $\tr B_\chi=2a_\chi-\sum_j z_j$. For sufficiency set $Q(t)=\prod_j(1+tz_j)$. The matrix determinant lemma and formal series expansion give
\[
 \det(I-tB_\chi)=Q(t)\left(1-\frac2L\sum_j\frac{tz_j}{1+tz_j}\right)
 =Q(t)\left(1+\sum_{r\ge1}(-1)^r 2a_{\chi^r}t^r\right).
\]
All coefficients are algebraic integers by the hypothesis applied to every power of $\chi$. Multiplying over $\chi$ gives a polynomial over $\mathbb Q$ since $U_M$ is rational in position space. Hence the characteristic polynomial is monic over $\Z$. Unitarity puts every root on the unit circle. Kronecker's theorem and diagonalizability give finite order.\hfill$\square$

\textbf{Theorem 2.} Put $H=\langle d_j-d_1:j\rangle$ and let $E$ be the exponent of $\langle d_j:j\rangle$ (one for the trivial group). For odd $L\ge3$, periodicity holds exactly when $\mu$ is uniform on $d_1+H$. Then $T_M=\lcm(2,E)$. Under this uniformity hypothesis, for $d=|\chi(H)|$ and $\alpha=\chi(d_1)$,
\begin{equation}
 \det(xI-B_\chi)=(x^d-\alpha^d)(x^d+\alpha^d)^{L/d-1}.\label{block}
\end{equation}

\textit{Proof.} Both $2a_\chi$ and $La_\chi$ are algebraic integers under periodicity, hence so is $a_\chi$ by coprimality. Each conjugate is $a_{\chi^k}$ for some $k$ coprime to $E$, hence has modulus at most one. If $a_\chi\ne0$, the product of its conjugates is a nonzero integer of modulus at most one. Every conjugate thus has modulus one. Equality in the triangle inequality forces all phases to agree (cf.~\cite{avg}). Thus $a_\chi=\alpha$ on characters trivial on $H$ and zero elsewhere. Fourier inversion gives uniformity. Conversely these coefficients satisfy Theorem~1.

Uniformity gives $d\mid |H|\mid L$, so $d$ is odd. Each $d$th root occurs $L/d$ times in $K'=K_\chi/\alpha$. The vectors $(K')^j s$, $0\le j<d$, are orthonormal by phase summation. On their span $K'$ acts as a cyclic permutation, with each $d$th root occurring once. There $K'A$ is a signed cycle with sign product $(-1)^{d-1}=1$. On their orthogonal complement it is $-K'$, losing one copy of each phase. This proves \eqref{block}. Every $\chi(d_j)$ occurs, and the other eigenvalues are negatives of such values. Characters separate points, so $E\mid T_M$. The trivial block supplies $-1$, giving the stated period.\hfill$\square$

\textbf{A noncyclic example.} In $G=(\Z/3\Z)^2$ take the three displacements $(0,1),(1,1),(2,1)$. They fill one coset of the horizontal subgroup and $T_M=6$. Changing the last displacement to $(2,0)$ makes the differences generate $G$. Three labels cannot be uniform on nine points, so the period becomes infinite.

\newpage
\head{3. Reversing the labels}
Suppose a permutation $P$ satisfies $d_{P(j)}=-d_j$. Write $P$ also for its permutation matrix and $h=\ord P$. When several labels realize the same step, reversing the displacement need not restore the original label after two applications. Thus we allow $P^2\ne I$. Define
\[
 U_F=S(I\otimes PA),\qquad B_{F,\chi}=K_\chi PA.
\]
The displacements are symmetric, so $a_\chi$ is real. Choose either root $\lambda_\chi$ of $x^2-2a_\chi x+1$.

\textbf{Theorem 3.} $U_F$ is periodic exactly when $U_M$ is periodic. In that case, for $L\ge3$,
\[
 T_F=\lcm\big(\{2,h\}\cup\{\ord\lambda_\chi:\chi\in\widehat G\}\big).
\]
\textbf{Corollary 3.1.} Under periodicity, for odd $L\ge3$ the period $T_F$ is $\lcm(2,h)$ if $H=\{0\}$ and $\lcm(4,h)$ otherwise.

\textit{Proof of Theorem 3 and Corollary 3.1.} Set $K=K_\chi$, $R=KP$ and $B=RA$. As $PKP^{-1}=K^{-1}$, we have $R^2=P^2$. Moreover $Rs=Ks$ and $R(Ks)=s$. On $V=\operatorname{span}\{s,Ks\}$,
\[
 Bs=Ks,\qquad B(Ks)=2a_\chi Ks-s.
\]
In dimension two this gives the stated quadratic. In dimension one $Ks=\pm s$ and the repeated root is the eigenvalue on $V$. On the invariant orthogonal complement $B=-R$ has finite order.

Finite order therefore implies integrality of $2a_\chi=\lambda_\chi+\lambda_\chi^{-1}$. Conversely if these sums are algebraic integers, so are the roots by transitivity. Every conjugate is a root of the corresponding quadratic for another character, since conjugation of roots of unity acts by a common power. Its average is real in $[-1,1]$, so both roots have modulus one. Kronecker's theorem gives roots of unity. Since $B$ is unitary, its restriction to $V$ is diagonalizable. Together with Theorem~1 this proves the equivalence.

The block-trace criterion is unchanged. Since $Ps=s$, we have $\tr B=2a_\chi-\sum_{P(j)=j}z_j$, and each fixed label satisfies $2d_j=0$, so each summand is $\pm1$.

At the trivial character $P$ commutes with $A$. If $(PA)^t=I$ for odd $t$, then $P^t=A$, impossible for $L\ge3$ since $A$ is not a permutation matrix. Thus $t$ must be even and $P^t=I$. These conditions suffice on each $V^\perp$, since $(-R)^t=P^t$ for even $t$. The root orders give precisely the remaining conditions. For odd $L$, Theorem~2 and symmetry give $a_\chi\in\{0,1,-1\}$. Zero occurs exactly when some character is nontrivial on $H$, equivalently when $H\ne\{0\}$ since characters separate points. This proves the formula.\hfill$\square$

\textbf{Example.} If all three displacements are zero and $P$ is a three-cycle, $T_F=6$. The order of the reversing permutation cannot in general be omitted.

\textbf{Even label counts.} For $L=4$ take $1,1,-1,-1$ in $\Z/5\Z$. Then $2a_\chi=\chi(1)+\chi(-1)$ is an algebraic integer for every character. Theorem~1 gives periodicity, yet the differences generate the group and the distribution is not uniform.

\textbf{The ordinary flip-flop case.} For periodic walks with odd $L\ge3$ and $P^2=I$, Corollary 3.1 gives period two for a single displacement and four otherwise. The quadratic on $V$ is the familiar spectral mapping relation for the Grover walk \cite{hig}. The next argument explains why no abelian hypothesis is needed for the corresponding fourth-power bound.

\newpage
\head{Odd degree and the usual flip-flop shift}
Consider a finite nonempty graph with $k\ge1$ outgoing arcs at each vertex. Let $J$ send each vertex basis vector to the uniform unit vector on those arcs. Suppose $W$ is an involution reversing arcs, allowing parallel arcs and loops. Count a fixed loop once and a pair of mutually reversed loops twice. Then $T=J^*WJ=M/k$ with $M$ the symmetric integer arc-count matrix. Put $U=W(2JJ^*-I)$. In our group model with $P^2=I$, the arc $(x,j)$ goes from $x$ to $x-d_j$. Thus $W=S(I\otimes P)$ sends it to $(x-d_j,P(j))$, and $U=U_F$.

\textbf{Proposition 3.2.} For odd $k$, this walk is periodic exactly when the spectrum of $T$ lies in $\{-1,0,1\}$. In this case its fourth power is the identity.

\textit{Proof.} For each member $v$ of an orthonormal eigenbasis of $T$ with eigenvalue $u$, the pair $Jv,WJv$ gives the same two-vector calculation as in Theorem~3, with $u$ replacing $a_\chi$. The spans for different basis vectors are orthogonal, and the remaining space carries $-W$. Thus periodicity forces $2u$ to be an algebraic integer. So is $ku$ by integrality of $M$. Oddness gives integrality of $u$ by B\'ezout. Its conjugates are eigenvalues of the rational symmetric contraction $T$, so the norm argument of Theorem~2 gives $u=0,1$ or $-1$. Conversely the quadratic roots and the remaining eigenvalues are fourth roots of unity.\hfill$\square$

For the related classification of odd-degree regular simple graphs under the additional assumption of integral adjacency spectrum see \cite[Lemma~5.5]{bb}. The proof of \cite[Lemma~3.1]{transfer} uses the same integrality argument (see also Lemmas~2.5 and~2.6 there) for perfect state transfer on Cayley graphs. Here periodicity suffices, and the argument requires neither transitivity nor simplicity.

In particular, a connected cubic simple graph cannot have least Grover period $2\ell$ for an odd positive multiple $\ell$ of three, since $2\ell$ does not divide four. This answers the question in \cite[arXiv version, Question~4.11]{ksy} in the negative. The same conclusion is recorded in \cite{cubic}.

The involution is essential to this argument: for a general label permutation the complementary space can retain the order of $P$.

\head{Finite tests for arbitrary label counts}
\textbf{Proposition 3.3.}
For $r$ distinct displacements and $L\ge3$, periodicity is equivalent to $U_X^{b_X}=I$ for either type $X$ (fix $P$ for $X=F$), where $\varphi$ denotes Euler's totient and
\[
 b_M=\lcm\big(\{2,E\}\cup\{n\ge1:\varphi(\lcm(n,E))\le r\varphi(E)\}\big),
 \qquad b_F=\lcm(12,E,h).
\]
The first test also holds for $L=2$. The candidate set is finite since $\varphi(n)\to\infty$.

\textit{Proof.} Assume periodicity. Write $K_0=\mathbb Q(\zeta_E)$ with $\zeta_E$ primitive. In the moving shift, differences of labels with equal displacement give eigenvalues $-\chi(d_j)$. The remaining block acts on vectors constant on each class and has a matrix of size $r$ over $K_0$ in the class indicator basis. An eigenvalue of order $n$ generates over $K_0$ an extension of degree $\varphi(\lcm(n,E))/\varphi(E)\le r$, as required.

In the reversing case put $n=\ord\lambda_\chi$ and $g=\gcd(n,E)$. The totient product formula, applied prime by prime, gives
\[
 [K_0(\lambda_\chi):K_0]
 =\frac{\varphi(\lcm(n,E))}{\varphi(E)}
 =\frac{\varphi(n)}{\varphi(g)}.
\]
If the degree is one, then $n\mid\lcm(2,E)$ by the totient formula. Otherwise the extension is quadratic since $\lambda_\chi$ satisfies $x^2-2a_\chi x+1=0$ with $a_\chi\in K_0$. Its nontrivial automorphism inverts $\lambda_\chi$. The power $\lambda_\chi^{n/g}$ has order $g\mid E$, hence lies in $K_0$. Being both fixed and inverted, it has order $g\le2$. Thus $2=\varphi(n)/\varphi(g)=\varphi(n)$ and $n\in\{3,4,6\}$. Theorem~3 gives the bound. Both converses are immediate.\hfill$\square$

\newpage
\head{4. Cycles and their ordinary zeta functions}
Take $G=\Z/N\Z$, $N\ge2$, $L=2m+1\ge3$, labels $j=-m,\ldots,m$, displacements $j$ modulo $N$ and $P(j)=-j$.

\textbf{Theorem 4.} In this setting
\[
 (T_M,T_F)=\begin{cases}(2N,4)&N\mid L,\\(\infty,\infty)&N\nmid L.\end{cases}
\]
Indeed, consecutive labels give $H=G$ and $E=N$. The displacements are uniform exactly when $N\mid L$, in which case $N$ is odd and $h=2$. Apply Theorem~2 and Corollary~3.1. For example $L=9$ gives periods $(6,4)$ at $N=3$ and two infinite periods at $N=27$.

For $L=3$, the moving-shift statement is \cite[arXiv version, Thm.~2.2]{three}. More generally, when $N\mid L$ the block at frequency $k$ is the block of the $L$-cycle at $kL/N$. For the flip-flop walk, Proposition~3.2 also gives a direct explanation: the normalized adjacency eigenvalues are the real Fourier averages. If periodic, they lie in $\{0,\pm1\}$, and consecutive labels force all nontrivial averages to vanish. Fourier inversion gives uniformity.

\textbf{The published formula.} We use the journal numbering and article pagination of \cite{ak}. Lemma~1 (p.~9; arXiv v1, Lemma~4.4) states that at $N=L$ the block polynomial is $(x-1)(x+1)^{L-1}$ for $k=0$ and $x^L-1$ for every $1\le k<L$.

\textbf{The spectrum.} Suppose $N\mid L$. A frequency $k$ has order $d=N/\gcd(k,N)$ and $\alpha^d=1$. Equation~\eqref{block} gives
\[
 (x^d-1)(x^d+1)^{L/d-1}.
\]
For $N=L$ and $k\ne0$ this equals $x^L-1$ exactly when $\gcd(k,L)=1$, since otherwise $-1$ is a root. The zero block in \cite[Lemma~1]{ak} is unchanged. 

\textbf{A direct check.} On the nine-cycle, take nine displacement labels $j=-4,\ldots,4$. Write $s$ for the constant unit vector in label space and $A=2ss^*-I$. At frequency $k=3$, put
\[
 K=\operatorname{diag}(e^{2\pi i kj/9})_j,\qquad v=e_0-e_3.
\]
Then $v\perp s$ and $Kv=v$, so the moving-shift block $KA$ sends $v$ to $-v$. Yet $-1$ is not a root of $x^9-1$, the polynomial given for this block in \cite[Lemma~1]{ak}.

The final set equality in the proof of \cite[Lemma~1, p.~13]{ak} requires $k$ to be a unit modulo $L$. Here only three phases occur, each three times. The missing multiplicities change the characteristic polynomial of the walk and hence its zeta functions. The least period remains $18$. For $N=L$, Theorem~4 above supplies a proof of the period in \cite[Thm.~3]{ak} independent of that lemma.

At $N=L=9$ each order-three block has polynomial $(x^3-1)(x^3+1)^2$. Summing traces of cubes over frequencies of orders $1,3,9$ gives $-7+2(-3)+6(0)=-13$ instead of $-7$.

\textbf{The determinant.} There are $\varphi(d)$ frequencies of order $d$, whence
\begin{equation}
 F(u)=\det(I-uU_M)^{-1}=\prod_{d\mid N}[(1-u^d)(1+u^d)^{L/d-1}]^{-\varphi(d)}.\label{ord}
\end{equation}
For each $d\mid N$, put $q=L/d$. Replacing $1+u^d$ by $(u^{2d}-1)/(u^d-1)$ contributes exponents $\varphi(d)(q-2)$ at $u^d-1$ and $-\varphi(d)(q-1)$ at $u^{2d}-1$, with total sign $(-1)^N=-1$. The case $q=1$ occurs only for $N=L$ and contributes a denominator at $d=L$.

\textbf{Nine vertices revisited.} At $L=N=9$ the orders $1,3,9$ give, respectively,
\[
 F(u)=-\frac{(u-1)^7(u^3-1)^2}{(u^2-1)^8(u^6-1)^4(u^9-1)^6}.
\]
The two order-three blocks each contribute a degree-nine factor different from the one in the published formula. The denominator degree minus the numerator degree is $94-13=81$, the dimension of the walk.

\newpage
\head{5. Three identities for every periodic cycle}
Use the exponents just obtained to record positive factors as a list $m_1,\ldots,m_a$ and negative ones as $\boldsymbol n=(n_1,\ldots,n_b)$, repeating degrees with their multiplicities. Thus
\[
 F(u)=-\frac{\prod_i(u^{m_i}-1)}{\prod_j(u^{n_j}-1)},\quad
 D=\sum_j n_j-\sum_i m_i=LN,\quad a-b=-N .
\]
Our $D$ is the negative of the weight $D$ in \cite[Thm.~1]{ak}. The last equality follows by summing $-\varphi(d)$ over $d\mid N$. For $I\subseteq\{1,\ldots,a\}$ set
\[
 x_I=z+D+\sum_{i\in I}m_i,\qquad \epsilon_I=(-1)^{|I|+1}.
\]
In the conventions of \cite{ak}, the auxiliary transform and absolute zeta function are
\[
 Z_F(w,z)=\frac1{\Gamma(w)}\int_0^\infty F(e^y)e^{-zy}y^{w-1}\,dy,
 \qquad \absz_F(z)=\exp\left(\left.\partial_w Z_F(w,z)\right|_{w=0}\right).
\]
With period vector $\boldsymbol n$ suppressed, use Barnes functions normalized by
\[
 \zeta_b(w,x)=\sum_{\nu\in\Z_{\ge0}^b}(x+\boldsymbol n\cdot\nu)^{-w},
 \qquad \Gamma_b(x)=\exp\left(\left.\partial_w\zeta_b(w,x)\right|_{w=0}\right),
\]
\[
 S_b(x)=\Gamma_b(x)^{-1}\Gamma_b\left(\sum_j n_j-x\right)^{(-1)^b}.
\]
The integral defining $Z_F$ converges absolutely for $\Re z>-D$ and $\Re w>N$, since $F(e^y)$ has a pole of order $N$ at zero and decays as $e^{-Dy}$ at infinity. We use $\Re w>b$ below to justify the individual series expansions.

The Barnes series starts in $\Re w>b$, $\Re x>0$. We use the Barnes continuation in $w$, regular at zero, and meromorphic multiple gamma functions in $x$ \cite{barnes}.

\textbf{Corollary 5 (absolute zeta formulas).} For the moving shift with $N\mid L$ the identities are
\begin{align}
 Z_F(w,z)&=\sum_I\epsilon_I\zeta_b(w,x_I),\label{mell}\\
 \absz_F(z)&=\prod_I\Gamma_b(x_I)^{\epsilon_I},\label{gam}\\
 \absz_F(-D-z)^{-1}&=\absz_F(z)\prod_I S_b(x_I)^{\epsilon_I}.\label{ref}
\end{align}

Equation~\eqref{mell} holds first for $\Re z>-D$, $\Re w>b$, then by continuation in $w$. Equation~\eqref{gam} defines the meromorphic continuation in $z$, also for $F_0$ below with its own lists. Both \eqref{gam} and \eqref{ref} are meromorphic identities in $z$.

\textit{Proof.} Apply the general formula reproduced in \cite[Thm.~1]{ak} (arXiv v1, Thm.~2.4; see also Kurokawa and Tanaka \cite{kt}) to $-F$, taking the power prefactor to be one. The lists have positive entries and $a,b\ge1$ by the order-one block. Negating the input negates the transform and reciprocates the absolute zeta function. To check the signs directly, write
\[
 F(e^y)=-e^{-Dy}\frac{\prod_i(1-e^{-m_i y})}{\prod_j(1-e^{-n_j y})}.
\]
For $\Re z>-D$ and $\Re w>b$, expand the numerator by subsets and the denominator by geometric series. Absolute convergence follows by bounding the term integrals by a finite sum of Barnes series at real parts, up to a constant. Termwise integration gives \eqref{mell}. Continuation and differentiation at zero give \eqref{gam}.

In the right side of \eqref{ref}, cancellation leaves gamma factors at $\sum_j n_j-x_I=-z+\sum_{i\in I^c}m_i$ with exponent $(-1)^b\epsilon_I$. On the left the same argument occurs for $I^c$ with exponent $-\epsilon_{I^c}$. These agree since $a-b=-N$ is odd.\hfill$\square$

\newpage
\head{6. Where the published identities first differ}
Take $N=L$, so $D=L^2$. Akahori et al.\ \cite[p.~10]{ak} give the following ordinary zeta function, which we denote by $F_0$:
\[
 F_0(u)=-\frac{(u-1)^{L-2}}{(u^2-1)^{L-1}(u^L-1)^{L-1}}.
\]
Its lists are $L-2$ ones and $L-1$ copies each of $2$ and $L$. Substituting these lists in the formulas of Corollary~5 gives exactly the three formulas of \cite[Thm.~4]{ak}, with $F_0$ as input. Specifically, in the journal (pp.~8--9; arXiv v1, Thm.~4.3), after renaming the argument $z$, the Barnes order is $2L-2$, $x_I=z+L^2+|I|$ and $\epsilon_I=(-1)^{|I|+1}$. The reflection multiplier there is $\prod_I S_{2L-2}(x_I)^{\epsilon_I}$ with this same list of periods. For prime $L$ the lists coincide with ours.

\textbf{Theorem 6.} For odd composite $L$ let $p$ be its least prime divisor. Then
\[
 g(z)=\absz_F(z)/\absz_{F_0}(z)
 \quad\text{has a pole of order}\quad c=\varphi(p)(L/p-2)>0
 \quad\text{at }z=-D-p .
\]
All three identities of \cite[Thm.~4]{ak} therefore require correction.

\textit{Proof.} For either input $J=F,F_0$ write $J(1/t)=t^D\sum_{k\ge0} c_k(J)t^k$. By the factor lists,
\[
 \sum_k c_k(J)t^k=-\prod_i(1-t^{m_i})\prod_j(1-t^{n_j})^{-1}.
\]
In \eqref{ord} the order-one block agrees with the published one. Each proper order $1<d<L$ replaces $\varphi(d)$ copies of $(1-t^L)^{-1}$ by as many copies of $(1-t^d)^{L/d-2}(1-t^{2d})^{1-L/d}$. The order-$L$ factors agree. Since $2p,L>p$ and every other proper divisor $d>1$ exceeds $p$, only the factors at $d=p$ can first differ in degree $p$. The leading minus sign reverses the sign of the linear term in $t^p$, so the first difference is $c_p(F)-c_p(F_0)=c$.

To see its effect on \eqref{gam}, count a pole positively and a zero negatively. At $x=-k$ the pole order of $\Gamma_b(x)$ equals the number of solutions of $\boldsymbol n\cdot\nu=k$ in nonnegative integers. Indeed, separating the last index at zero in the Barnes series gives
\[
 \Gamma_b(x;\boldsymbol n)=\Gamma_b(x+n_b;\boldsymbol n)\,
 \Gamma_{b-1}(x;n_1,\ldots,n_{b-1}).
\]
Iterate until the shifted argument is positive, where the exponential is finite and nonzero, and induct from $\Gamma_0(x)=1/x$. Hence the signed pole order of $\absz_J$ at $-D-k$ is exactly $c_k(J)$ by the subset expansion. For $L=9$ the pole orders of $\absz_F$ and $\absz_{F_0}$ at $-84$ are $93$ and $91$, respectively. Their ratio $g$ has a double pole.

Indeed, each subset $I$ contributes $\epsilon_I$ times the number of solutions of $\boldsymbol n\cdot\nu=k-\sum_{i\in I}m_i$, with no solutions for a negative right-hand side. This is precisely the coefficient extraction above. Since the lower coefficients agree, the ratio has neither zeros nor poles at $-D-j$ for $0\le j<p$.

Thus \eqref{gam} differs from the published product, and equality in \eqref{mell} with the published sum would imply equality of the products. If the published reflection factor worked for $F$, division by the identity for $F_0$ would give $g(z)g(-D-z)=1$. At the reflected point $p>0$ all gamma arguments are positive, so both products are finite and nonzero, contradicting the pole.\hfill$\square$

 \textbf{First trace discrepancy.} In the setting of Theorem~6, let $\tau_0(k)$ be the sum of the $k$th powers of the eigenvalues predicted by the block polynomials in \cite[Lemma~1]{ak}. Then $\tr(U_M^k)=\tau_0(k)$ for $1\le k<p$, whereas $\tr(U_M^p)-\tau_0(p)=-pc=-p(c_p(F)-c_p(F_0))$. Indeed, for $1<d<L$ the actual block roots comprise one full set of $d$th roots of unity and $L/d-1$ copies of their negatives. Their power sums vanish unless $d\mid k$, and the predicted $L$th roots contribute zero for $k<L$. At $k=p$ only the $\varphi(p)$ blocks of order $p$ change the sum, each contributing $p-(L/p-1)p$ by \eqref{block}. The factor $-p$ also follows by taking the logarithmic derivative of $F(1/t)/F_0(1/t)=1-ct^p+O(t^{p+1})$, since both root multisets are invariant under inversion.

\newpage
\head{Research methods and disclosure}
Hidenobu Sugawara directed the project and coordinated the exchange of manuscripts and checks. OpenAI GPT, Anthropic Claude and Google Gemini models were used for conjecture generation, proof development, literature searches, computation, manuscript drafting and internal review. We used Python for exact arithmetic. Internal AI reviewers suggested the multigraph formulation in Proposition~3.2 and the trace interpretation of Theorem~6. Responsibility for the manuscript rests with the human author. This work has not undergone external peer review or formal proof verification.

\textbf{Reproducing the nine-vertex check.} Index rows and columns by pairs $(x,j)$ with $x\in\Z/9\Z$ and $-4\le j\le4$. Form the integer matrix $B=9U_M$ by placing $2-9\delta_{jh}$ at row $(x+j,j)$ and column $(x,h)$, with other entries zero. Direct integer multiplication gives
\[
 \tr(B^3)=-13\cdot9^3,\qquad B^{18}=9^{18}I,
 \qquad B^t\ne9^t I\quad(t=1,2,3,6,9).
\]
This checks the example in Section~4 without a Fourier decomposition.


{\small
\begin{thebibliography}{99}\setlength{\itemsep}{0pt}\setlength{\parskip}{1pt}
\bibitem{ak} J. Akahori, N. Konno, I. Sato and Y. Tamura, Periodicity and absolute zeta functions of multi-state Grover walks on cycles, \emph{Int. J. Quantum Inf.} \textbf{23}(4) (2025), 2550007. \href{https://arxiv.org/abs/2501.18600v1}{arXiv:2501.18600v1}. \doi{10.1142/S0219749925500078}.
\bibitem{ito} N. Ito, T. Matsuyama and T. Tsurii, Periodicity of Grover walks on complete graphs with self-loops, \emph{Linear Algebra Appl.} \textbf{599} (2020), 121--132. \doi{10.1016/j.laa.2020.04.003}.
\bibitem{ts} T. Tsurii and N. Ito, A group structure arising from Grover walks on complete graphs with self-loops and its application, \emph{Discrete Math.} \textbf{349}(7) (2026), 115036. \doi{10.1016/j.disc.2026.115036}. \href{https://arxiv.org/abs/2602.13686}{arXiv:2602.13686}.
\bibitem{avg} C. Panraksa and P. Ruengrot, A note on average of roots of unity, \emph{Amer. Math. Monthly} \textbf{124}(2) (2017), 170--174. \doi{10.4169/amer.math.monthly.124.2.170}.
\bibitem{barnes} S. N. M. Ruijsenaars, On Barnes' multiple zeta and gamma functions, \emph{Adv. Math.} \textbf{156} (2000), 107--132. \doi{10.1006/aima.2000.1946}.
\bibitem{three} T. Kajiwara, N. Konno, S. Koyama and K. Saito, Periodicity for the 3-state quantum walk on cycles, \emph{Quantum Inf. Comput.} \textbf{19} (2019), 1081--1088. \doi{10.26421/QIC19.13-14-1}. \href{https://arxiv.org/abs/1907.01725}{arXiv:1907.01725}.
\bibitem{early} J. Akahori, N. Konno, I. Sato and Y. Tamura, Absolute zeta functions and periodicity of quantum walks on cycles, \emph{Quantum Inf. Comput.} \textbf{24} (2024), 901--916. \doi{10.26421/QIC24.11-12-1}. \href{https://arxiv.org/abs/2405.05995}{arXiv:2405.05995}.
\bibitem{god} C. Godsil and H. Zhan, \emph{Discrete Quantum Walks on Graphs and Digraphs}, Cambridge University Press, 2023.
\bibitem{hig} Y. Higuchi, N. Konno, I. Sato and E. Segawa, Spectral and asymptotic properties of Grover walks on crystal lattices, \emph{J. Funct. Anal.} \textbf{267} (2014), 4197--4235. \doi{10.1016/j.jfa.2014.09.003}.
\bibitem{bb} K. Bhakta and B. Bhattacharjya, Grover walks on unitary Cayley graphs and integral regular graphs, \href{https://arxiv.org/abs/2405.01020}{arXiv:2405.01020} (2024).
\bibitem{kt} N. Kurokawa and H. Tanaka, Absolute zeta functions and the automorphy, \emph{Kodai Math. J.} \textbf{40}(3) (2017), 584--614. \doi{10.2996/kmj/1509415235}.
\bibitem{hk} Y. Higuchi, N. Konno, I. Sato and E. Segawa, Periodicity of the discrete-time quantum walk on a finite graph, \emph{Interdiscip. Inform. Sci.} \textbf{23} (2017), 75--86. \doi{10.4036/iis.2017.A.10}.
\bibitem{transfer} K. Bhakta and B. Bhattacharjya, A complete classification of perfect state transfer in Grover walks on abelian Cayley graphs, \href{https://arxiv.org/abs/2610.21946}{arXiv:2610.21946} (2026).
\bibitem{ksy} S. Kubota, H. Sekido and K. Yoshino, Regular graphs to induce even periodic Grover walks, \emph{Discrete Math.} \textbf{348} (2025), 114345. \doi{10.1016/j.disc.2024.114345}. \href{https://arxiv.org/abs/2307.13227}{arXiv:2307.13227}.
\bibitem{cubic} \raggedright trureturing, \emph{Cubic Grover walks and odd periods}, accessed 3~January~2027.\\Knowledge node \url{https://www.trureturing.org/knowledge/node/8996466d2d20e7b714b32fd245495bc63c778c311a4e1d895aca3f873d57889a/}.\\Lean source (fixed revision): \url{https://github.com/the-omega-institute/trureturing/blob/31fce4e1080a33d074235c060d97c0cdb0a4079c/D5/S3/Quantum/Dynamics/CubicGroverTwiceOddPeriod.lean}.
\end{thebibliography}}
\end{document}